\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,tikz}
\usepackage[hmargin=1.00in,vmargin=0.90in]{geometry}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black]{hyperref}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\ifdefined\pdftrailerid
  \pdftrailerid{Robert Barritz, The 2-primary torsion at thirteen labels on the five-rung ladder, Provisional Preprint Version 1, 19 November 2026}
\fi
\hypersetup{pdftitle={The 2-primary torsion at thirteen labels on the five-rung ladder},
  pdfauthor={Robert Barritz},pdfsubject={Provisional preprint, Version 1},
  pdfkeywords={ordered configuration spaces, graph braid groups, integral homology, 2-primary torsion, ladder graphs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\tors}{\operatorname{Tors}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\suppref}[1]{\textnormal{\hyperlink{support}{[Support, #1]}}}
\PaperTitle{The \(2\)-primary torsion at thirteen labels\\ on the five-rung ladder}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{19 November 2026}

\begin{document}
\PaperTitleBlock

\begin{abstract}
Let \(G=P_5\square K_2\), and let \(F_n(G)\) be the space of \(n\)
ordered distinct points in its geometric realization.
We compute the \(2\)-primary torsion of \(H_4(F_{13}(G);\Z)\)
as \((\Z/2)^{777348}\).
The signed integral boundary gives \(12{,}012\) relations with one parked
label and \(765{,}336\) relations from seven-label end generators.
Each relation doubles an integral class, and deletion and exterior-coordinate
maps together split off the lattice of these classes. The comparison places
all other possible torsion in \(8{,}580\) copies of one nine-label
adjacent-column homology group. Three order-\(27\) fixed-space
comparisons of its boundary rule out further \(2\)-primary torsion.
\end{abstract}

\PaperAssuranceStatus{The thirteen-label result is provisional.
AI reviewers examined the signed comparison, the class split and
selected computations. Project replays reproduced the four large
projected ranks. Nine of the thirty ordinary ranks rely on their
original runs. The proof has had no qualified human mathematical
review. Establishing the result still requires complete mechanical
verification or qualified mathematical examination of the written
proof and its computational inputs.}

\section{Introduction}
For a finite label set \(S\), put
\(F_S(G)=\{x:S\to |G|\mid x\text{ is injective}\}\) with the
subspace topology, and write \(F_n(G)\) when \(S=\{1,\ldots,n\}\).
For a finitely generated abelian group \(A\), write \(\tors A\) for its
torsion and \(\tors_2 A\) for the subgroup killed elementwise by powers
of two. A sublattice is \emph{primitive} if its quotient is free abelian.

Chettih and L\"utgehetmann proved torsion-freeness of ordered configurations
on trees with loops and posed the general torsion-freeness conjecture
\cite[Conjecture~3]{cl}. See also
\cite[Conjecture~1.7]{hkw} for the conjecture and the study of
large-label homology over fields. The first paper on this ladder
constructs \(924\) independent order-two classes in \(H_4(F_{12}(G);\Z)\)
\cite[Theorem~1]{first}. The sequel computes the full torsion at twelve
labels and proves vanishing of degree-four torsion through eleven
\cite[Theorem~1]{sequel}. Theorem~\ref{thm:main} gives a provisional
counterexample to both ordered torsion-freeness conjectures on the
planar graph \(G\). The unordered setting has separate torsion
results and questions \cite{kopark,asymptotic,an-torsion}.
At thirteen labels, the shared end kernel has
additional directions, and the adjacent-column boundary on nine labels
enters the computation.

\begin{theorem}\label{thm:main}
For the five-rung ladder \(G=P_5\square K_2\),
\[
                  \tors_2 H_4(F_{13}(G);\Z)
                    \cong (\Z/2)^{777348}.
\]
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.70cm]
  \draw[thick] (0,0)--(4,0) (0,1)--(4,1);
  \foreach \x in {0,1,2,3,4} {\draw[thick] (\x,0)--(\x,1);}
  \foreach \x in {0,4} {
    \draw[thick,fill=white] (\x,0) circle (2.8pt);
    \draw[thick,fill=white] (\x,1) circle (2.8pt);
  }
  \foreach \x/\name in {1/L,2/M,3/R} {
    \fill (\x,0) circle (2.5pt);
    \fill (\x,1) circle (2.5pt);
    \node[below] at (\x,-.1) {\(\name\)};
  }
  \draw[densely dashed,gray] (1.5,-.22)--(1.5,1.22);
  \draw[densely dashed,gray] (2.5,-.22)--(2.5,1.22);
\end{tikzpicture}
\caption{Suppress the four open vertices. Each end column then has
two distinct internal arcs. The dashed lines cut the two rail edges
between consecutive columns.}
\label{fig:ladder}
\end{figure}

We first reduce the full incoming boundary to a signed relation on the
balanced product of the end kernels. We then construct all halves of the
relations and prove that they span an integral direct summand. This gives
a comparison for the whole torsion group before any prime is specified
(Proposition~\ref{prop:l122}). The last step applies the nine-label boundary
test at two.

\section{The chain complex and the full incoming boundary}
\label{sec:model}
Suppressing the four bivalent vertices is a homeomorphism on graph
realizations, hence also on ordered configuration spaces. In the reduced
graph (Figure~\ref{fig:ladder}), use one factor for each column. A cut
has two rails and an independent ordered word on each. A cut could
sit anywhere in either word. Balancing over the word algebra on the
two rails identifies these placements. Word order in the completed
rail is left to right. At the two ends we also use the outward
convention for local seam words.

A cubical state records a stationary word on each edge and an empty
state, occupant, or active move at each vertex. Each move chooses one
incident half-edge and a label. A label occurs exactly once. Removing a
moving coordinate acts by insertion at the chosen end of the edge
word minus occupancy of the vertex, with sign \((-1)^e\) for \(e\)
earlier active coordinates. Order vertices \(L_T,L_B,M_T,M_B,R_T,R_B\).
Appendix~\ref{app:geometry} constructs the cubical spine and gives the
integral signed comparison with singular homology.

Reference moves pair by a unit with occupants. After cancelling those
pairs and transferring the local mark complexes as in
Appendix~\ref{app:matrix}, write \(C_i\) for the complex of column \(i\).
Its groups in degrees zero, one and two are free seam modules, using
empty seam words in the free generators. The middle groups are free
bimodules. The cancellations are integral and seam-linear, so the
balanced product \(C=C_L C_M C_R\) is chain homotopy equivalent to the
ordinary cubical chains. In particular we can compute \(H_4(F_S(G);\Z)\)
using the balanced product with its tensor signs. For a column \(i\) use
\[
 X_i=C_{2,i},\qquad Z_i=\ker d_{2,i},\qquad
 U_i=\im d_{2,i},\qquad K_i=\ker d_{1,i},\qquad H_i=K_i/U_i.
\]
Juxtaposition balances on the shared cut. We work throughout in
distinct-label degrees. Tensoring coefficient families sums over
disjoint decompositions of the total label set.

\begin{lemma}\label{lem:cut}
The images of \(d_{1,i}\) and \(d_{2,i}\) are primitive.
Over \(\Z\) or a field, \(K_i\) and \(Z_i\) are projective on each
interface individually. Balancing on that interface with either module
is exact and preserves coefficient freeness. Each end \(Z_i\) has a
homogeneous free seam-word basis.
\end{lemma}

\begin{proof}
The degree-one maps are incidence. For degree two, cut a local
column into stars at its internal arcs. Let \(E_{\mathrm{int}}\)
be the word algebra on this cut, with one independent word per arc.
There is one arc in the middle column and there are two at each end.
For the star chain groups \(A_j\) in degree one and \(B_j\) in degree
zero, let \(I_j\) be the incidence image and \(N_j=B_j/I_j\). The two projections of the top differential
have primitive images, since the opposite star chain groups are free
on the internal cut. Inside the direct sum of the two projected
images, the cokernel of the signed joint image is \(I_1\otimes_{E_{\mathrm{int}}} I_2\).
Indeed, write the two components using preimages in \(A_1\otimes_{E_{\mathrm{int}}} A_2\),
absorb the sign into one component, and take their difference modulo
the two projection kernels. Right exactness identifies this quotient
with the asserted tensor product. Its possible torsion is in
\(\Tor_1^{E_{\mathrm{int}}}(N_1,I_2)\cong
\Tor_2^{E_{\mathrm{int}}}(N_1,N_2)\). The remaining image is a subgroup
of \(B_1\otimes_{E_{\mathrm{int}}} I_2\), a free coefficient group.

On one rail the augmented cut resolution of the word algebra has
boundary \(u\otimes a\otimes v\mapsto ua\otimes v-u\otimes av\)
and augmentation given by concatenation. On each completed word these
are the edges, vertices and augmentation of the path of cut positions.
Taking the tensor product over the arcs of a cut gives a word-algebra
bimodule resolution of length at most two. This applies both to
the internal star cut and to either two-rail interface. The resolution
splits on either side starting with the free terminal module.
Tensoring on the chosen side gives a free resolution of length at
most two for a coefficient-free module. After tensoring with the
second coefficient-free input, the top homology is a subgroup of a
free coefficient group. This controls the indicated \(\Tor_2\), which
vanishes for the one-arc cut. This proves primitive
degree-two image for the two stars. Local chain homotopy equivalence
preserves \(H_1\), and \(C_1/\im d_2\) is an extension of
\(\im d_1\) by \(H_1\). This gives primitivity in the transferred complex.

The local cokernels are coefficient-free. On one cut, \(K_i,Z_i\) are
their respective second syzygies in free chain groups. Dimension shifting
through the length-two resolutions gives vanishing of the first Ext functor for each syzygy over the
chosen interface algebra, hence projectivity on that cut. A direct summand of
a free module gives the exactness and freeness assertions. At an end
the augmentation quotient of \(Z_i\) is free by this assertion, using
the module with only the empty-word degree. Lifts of its homogeneous
basis generate by induction on label count. Projectivity splits the
surjection from the resulting free module. Its kernel has zero
augmentation quotient and vanishes by the same induction.
\end{proof}

\subsection{The signed projection and its lower quotient}
Write \(abc\) for the local degrees \((a,b,c)\), and let
\(I=\im D_5\). Write \(C_4=A\oplus B\), where \(A\) has the types
\(022,202,220\) and \(B\) has \(112,121,211\). The full degree-five
source has types \(122,212,221\). Each of its three projections to
\(A\) comes from one source type and has primitive incidence image
because the other two factors are free on the cuts. Hence
\(A/\operatorname{pr}_A I\) is free. The common source kernel is
\(K_L X_M X_R\oplus X_L K_M X_R\oplus X_L X_M K_R\).

The two incidence maps from each of the three types of \(B\) reach
six separate targets, of types \(012,102,021,120,201,210\).
Their common kernel is
\[
  \mathcal S=\mathcal P\oplus\mathcal Q\oplus\mathcal T,\qquad
  \mathcal P=K_LK_MX_R,\quad \mathcal Q=K_LX_MK_R,\quad
  \mathcal T=X_LK_MK_R .
\]
For \(\mathcal P,\mathcal T\) this follows from successive balancing
on one interface by Lemma~\ref{lem:cut}. For \(\mathcal Q\), fix a
free middle square and use coefficient tensor products of end modules.
Thus \(B/\mathcal S\) embeds in the sum of the six free chain targets.
Since \(D_4D_5=0\), we have \(I\cap B\subseteq\mathcal S\).

For the projection to \(\mathcal Q\), fix a free middle square. The image is
\(U_L\otimes K_R+K_L\otimes U_R\), with intersection \(U_L\otimes U_R\).
Both statements follow by splitting the two primitive inclusions
\(U_i\subset K_i\) on their coefficient groups. Hence
\(\mathcal Q/\operatorname{pr}_{\mathcal Q}(I\cap B)\) is free. The two incident signs are \(-d_{2,R}\) from
\(122\) and \(+d_{2,L}\) from \(221\). Equal cancelling projected
values lift through the two end maps to a \(222\) chain. Subtract its
degree-six boundary, with the sign chosen to remove the common value.
This leaves the degree-five boundary unchanged and removes the common
value from both components individually. The source for boundaries
in \(\mathcal P\oplus \mathcal T\) can therefore be taken to be
\[
 K_L X_M Z_R\ \oplus\ X_L K_M X_R\ \oplus\ Z_L X_M K_R.
\]

Apply the top boundary of the retained square on the right of \(\mathcal P\)
and on the left of \(\mathcal T\). Their new targets are \(\mathcal P'=K_LK_MU_R\)
and \(\mathcal T'=U_LK_MK_R\). For example, balance the middle incidence
sequence with \(K_L\) on the left. It remains exact, its two chain
groups are free on the right, and its final cokernel has free
coefficients by Lemma~\ref{lem:cut}. Thus \(K_LK_M\) is a second
syzygy on the right and is projective by the same length-two
resolution. Applying it to \(Z_R\to X_R\to U_R\) identifies the
kernel of \(\mathcal P\to\mathcal P'\) as \(K_LK_MZ_R\) and shows
\(\mathcal P'\) is coefficient-free. Apply the reflected argument for
\(\mathcal T\). Put \(\mathcal W=\mathcal P\oplus\mathcal T\) and
\(\mathcal R_0=\ker(\mathcal W\to\mathcal P'\oplus\mathcal T')\).

Only the middle-one term contributes to \(\mathcal P'\oplus \mathcal T'\). Its
projection factors through the surjection \(X_LK_MX_R\to V\) and the
map
\begin{equation}\label{eq:delta}
        V=U_LK_MU_R \xrightarrow{\Delta} \mathcal P'\oplus \mathcal T',
                 \qquad v\longmapsto(i_Lv,-i_Rv),
\end{equation}
where \(i_L,i_R\) use \(U_i\subset K_i\) on the indicated end.
The signs come from differentiating the left and right squares in
degrees \(212\). Right exactness shows that the kernel of the
surjection is the sum of the two images formed by replacing \(X_L\)
or \(X_R\) by its \(Z\). Their lower images are \(U_LK_MZ_R\)
and \(Z_LK_MU_R\), respectively. The other two source terms add
\(K_LU_MZ_R\) and \(Z_LU_MK_R\). Write \(J_{\mathrm{low}}\) for
the sum of these four images in \(\mathcal R_0\).
Right exactness identifies the lower quotient as
\begin{equation}\label{eq:lower}
  \mathcal R=\mathcal R_0/J_{\mathrm{low}}
          \cong (H_LH_M Z_R)\oplus(Z_L H_M H_R).
\end{equation}
A vector \(v\in\ker\Delta\) contributes a signed relation
\(\gamma(v)\in\mathcal R\) by any lift through \(X_LK_MX_R\).
The computation of \(J_{\mathrm{low}}\) gives independence of
the lift. Every remaining boundary in \(\mathcal R_0\) arises from
the three normalized source types above with zero image under the
signed projection. Therefore
\[
          (I\cap\mathcal R_0)/J_{\mathrm{low}}=\im\gamma
                \quad\text{in }\mathcal R .
\]

Under a surjection \(F\to G\), the map from \(F/I_F\) to \(G\)
modulo the projected image of \(I_F\) has kernel
\(\ker(F\to G)/(I_F\cap\ker(F\to G))\).
Apply this to \(C_4\to A\), then use \(I\cap B\subseteq\mathcal S\)
before projecting \(\mathcal S\) to \(\mathcal Q\) and \(\mathcal W\)
to \(\mathcal P'\oplus\mathcal T'\). Thus \(\mathcal R/\im\gamma\)
embeds in \(C_4/I\) with successive quotient factors
\[
\begin{gathered}
 A/\operatorname{pr}_A I,\qquad B/\mathcal S,\qquad
 \mathcal Q/\operatorname{pr}_{\mathcal Q}(I\cap B),\\
 (\mathcal P'\oplus\mathcal T')/\im\Delta .
\end{gathered}
\]
The first three are free by the arguments above. The last is free
once \(\im\Delta\) is primitive.

\subsection{Pooling and the common kernel}\label{sec:pool}
Write \(k\) for \(\Z\) or a field, \(E_L,E_R\) for the cut algebras
over \(k\), and \(\Lambda=k[t_a:a\in S]\), used in distinct-label
degrees. Pooling sends a seam word to the product of its letters.
The degree-one middle moves \(\mathcal T_a,B_a\) in
Appendix~\ref{app:transfer} move a cut past \(a\) on their own rail.
With a cut next to a chosen letter and the other cut at a chosen
insertion position, the move \(E_a\) transfers that letter between
rails. Hence each support gives one component of the middle
incidence graph. This identifies \(H_0(C_M)=\Lambda\) as a bimodule
with pooling on both sides.

Let \(E=E_L\otimes_k E_R^{\mathrm{op}}\) and
\(N=U_L\otimes_k U_R\) with the right \(E\)-action
\((u\otimes v)(a\otimes b^{\mathrm{op}})=ua\otimes bv\).
The middle is a left \(E\)-module with action
\((a\otimes b^{\mathrm{op}})m=amb\). Write \(B_M=\im d_{1,M}\).
The exact sequences \(K_M\to C_{1,M}\to B_M\) and
\(B_M\to C_{0,M}\to\Lambda\), with free middle terms, identify
\[
  \ker(U_LK_MU_R\to U_L C_{1,M}U_R)
               \cong \Tor_1^E(N,B_M)\cong\Tor_2^E(N,\Lambda).
\]
The same comparison for \(K_L\otimes U_R\) and \(U_L\otimes K_R\)
has zero \(\Tor_2\). These modules have projective dimension at
most one over \(E\): the \(K\) factor is projective on its own cut
and the other end has the free resolution \(Z_i\to X_i\to U_i\).
Tensor the two end resolutions over \(k\), support by support.
They are coefficient-split, and the terms on distinct cuts are
projective over \(E\). Hence both retained targets \(\mathcal P',\mathcal T'\) inject
into their versions with middle degree one. There the pair of
end inclusions is injective on \(U_L C_{1,M}U_R\) by fixing a free
middle generator and taking coefficient tensor products.
It follows that the shared kernel of the actual signed map is
exactly the displayed \(\Tor_2\).

Pool the two end resolutions and denote the induced maps by
\(\bar J_i:\bar Z_i\to\bar X_i\).
They are maps between free \(\Lambda\)-modules in distinct-label
degrees. The tensor product over \(\Lambda\) computes the top
homology of the resolution tensor just used to calculate \(\Tor_2\).
With \(\mathcal K_i=\ker\bar J_i\), taking the right kernel first gives
\begin{equation}\label{eq:pool}
  \ker\Delta \cong
  \ker(\bar J_L\otimes 1 :
       \bar Z_L\otimes_\Lambda\mathcal K_R\longrightarrow
       \bar X_L\otimes_\Lambda\mathcal K_R).
\end{equation}
This follows because the left factors are free and the two components
of the top differential have separate targets.

The integral source \(V\) is free as an extension of its image in
the free target by the kernel, which is a subgroup of the free
pooled top term. All inputs to \(V\) and \(\mathcal P',\mathcal T'\) commute with
base change: local primitive boundary images give this for
\(K_M,K_L,K_R,U_L,U_R\). The quotient presentation gives base
change for the balanced tensor. This argument also identifies the map
after base change, so equal kernel ranks below will imply
integral primitivity of \(\im\Delta\).

\section{All relations at thirteen labels}
\label{sec:relations}
At either end a square has two internal words of length at least two.
Thus the minimum support of a homogeneous exterior kernel generator is
four. All ranks here concern a fixed set of labels, before allowing
disjoint padding.

\subsection{Seven-label end generators}\label{sec:end}
A square on a seven-set has coordinates \([x,y;t,b]\). The first
two words are internal and the last two are outward seam words.
Put \(F_rX=\langle[x,y;t,b]:|x|+|y|\le r\rangle\),
\(F_rZ=Z\cap F_rX\), and let \(p:X\to\bar X\) forget outward order
and rail. The restriction on cycles factors through
\(\rho:Z\to\bar Z\) followed by \(\bar J\).
The four words are specified by one permutation and their lengths.
With \(r\) internal letters there are \(r-3\) internal splits and \(8-r\)
seam splits.

We use the end calculations through six labels of \cite[\S4]{sequel}.
On each support of size \(4,5,6\) respectively, the homogeneous free
generator counts are \(6,140,1850\). Their ordinary leading ranks are
\(6,140,1849\). The additional six-label generator is the literal
pooled-zero cycle \(z\). The ordinary generators project onto primitive
unparked rows of their own support. This gives an integral pooled left
inverse on their monomial multiples. Indeed, on each support project to
rows whose internal support is precisely that set, and use a left inverse
of the unparked matrix there. In descending order of support size, subtract
each recovered ordinary component before the next readout. Pooling
preserves internal support when a monomial is appended. Thus the readout
is \(\Lambda\)-linear and survives base change. The exact through-six
certificates and fixture are in \suppref{E0}.

In grade seven let \(P_{\mathrm{pad}}\subset Z\) be the unpooled pads
of these generators. It is a summand by end freeness: a free basis
through six extends by lifting the higher augmentation grades.
From a size-\(j\) support there are \((7-j)!(8-j)\) seam placements.
Consequently
\[
 \rank P_{\mathrm{pad}}=5{,}040+17{,}640+25{,}900=48{,}580,\qquad
 \rank \rho(P_{\mathrm{pad}})=16{,}100.
\]
In the pooled group the seven monomial multiples of the six-label
detector have zero image, and the remaining \(16{,}093\)
ordinary images span a primitive subgroup by the descending readout.

For the lower internal counts the finite end calculation gives
\[
\begin{array}{crrr}
\toprule
\text{Internal counts}&\#\text{ squares}&\rank d_2|_{F_rX}
                                       &\rank p(F_rZ)\\
\midrule
4&20{,}160&15{,}120&210\\
4\text{--}5&50{,}400&27{,}497&3{,}150\\
4\text{--}6&80{,}640&31{,}837&16{,}093\\
\bottomrule
\end{array}
\]
The certificate \suppref{E1} uses integer column operations with
unit pivots and carries pooled coordinates along. A dependent
column gives a kernel vector with coefficient one on that column's
original coordinate and all its other terms on earlier independent
columns. These vectors form a basis by triangular elimination.
Reducing their pooled images checks the last column of the table.
One alternate traversal instead starts with \(311\) relative
boundary pivots and \(1{,}849\) zero columns on each six-set and
parked rail. Both certify the displayed low-count ranks and unit pivots.

Now \(F_6Z\) has rank \(48{,}803\) and contains \(P_{\mathrm{pad}}\).
The equality of pooled ranks and the primitive ordinary image give
\(p(F_6Z)=p(P_{\mathrm{pad}})\).
Let \(W_S=F_6Z/P_{\mathrm{pad}}\), free of rank \(223\).
Its basis extends to the degree-seven free generators because
\[
       (Z/P_{\mathrm{pad}})/W_S \cong \pi_S Z
\]
is free, where \(\pi_S\) retains the unparked rows. Choose lifts of the
\(223\) generators and subtract ordinary pads with the same pooled
value. These normalized lifts have pooled image zero.
The unparked image itself is primitive, by the equality
\[
   \pi_S Z = \ker\bigl(X/F_6X \xrightarrow{d_2}
                               C_{1}/d_2(F_6X)\bigr).
\]
Here the image of this induced map is primitive as well: both
\(d_2(F_6X)\) by the unit pivots and \(d_2(X)\) by
Lemma~\ref{lem:cut} are primitive in \(C_1\).
It follows that the equality and its rank commute with reduction to a
field. Add the unparked lifts as the ordinary degree-seven generators.
Their row readout extends the descending left inverse just described.
All the generators and readout identities are defined integrally.

In degrees at most seven the resulting pooled kernel is freely generated,
as a graded \(\Lambda\)-module in that range, by \(z\) on each six-set
and the normalized \(W_S\) on each seven-set. In particular it first
appears in degree six. In \eqref{eq:pool} the left generators have support
at most seven. The ordinary left summands split injectively after tensoring
with the right kernel, leaving only left six- or seven-label kernel
generators. In these summands the right kernel also has support at most
seven. On thirteen labels the resulting basis consists of
\[
\begin{array}{llr}
\text{parked} & z_S\,t_a\,z_T,\quad |S|=|T|=6,\quad
                   S\sqcup\{a\}\sqcup T=[13]
             & 13\binom{12}{6}=12{,}012\\[2pt]
\text{new} & \text{normalized seven-label generator paired with }z,\ 
                  \text{in either order}
             & 2\binom{13}{7}\cdot223=765{,}336 .
\end{array}
\]
The integral splittings give a kernel basis of size \(777{,}348\)
over \(\Q\) and over every prime field \(k\).
The free source and target commute with base change, so over each
such field \(\rank(\Delta\otimes k)=\rank_{\Z} V-777{,}348\).
Smith normal form then gives \(\im\Delta\) primitive: a nonunit
nonzero diagonal entry would force a rank drop at a prime dividing it.

\subsection{The signed lifts and the adjacent homology}
\label{sec:lifts}
For a fixed \(j\)-set let \(A_j=H_2(C_L C_M;\Z)\) on that set, retaining
the two exterior seam words of the middle column. Use the reflected
identification for \(C_M C_R\).
The mixed group \(H_LH_M\) maps into \(A_j\) with free quotient, even
if \(A_j\) has torsion. To see this, project the adjacent degree-three
boundary to pure degrees \(02\) and \(20\). The two local degree-one
images are primitive by incidence and the freeness of the opposite
square on the cut. The restricted source remaining is \(K_L X_M\oplus
X_L K_M\). Its image is in \(K_LK_M\) and is \(U_LK_M+K_LU_M\).
The mixed carrier is primitive in degree \(11\), as the intersection
of two incidence kernels into free groups. The intersection equals
\(K_LK_M\) by one-cut exactness. This places \(H_LH_M\) primitively in
the full degree-two chain quotient, and its classes are cycles.
The quotient of that chain quotient by \(A_j\) is \(\im D_2\), which
is free. In particular these three groups have the same torsion,
and a mixed class divisible by two in \(A_j\) has a half in \(H_LH_M\).

Now let \(v=\sum_i x_i a_i\) and \(u=\sum_j b_j y_j\) be end cycles
with zero pooled image, using free end-square generators \(x_i,y_j\).
Write \(m_0\) for the empty middle state. For each fixed square the sum
of the coefficients of the matching seam expressions after pooling
is zero. Choose middle one-chains \(h_i,k_j\) with
\(d_Mh_i=a_i m_0\) and \(d_M k_j=m_0 b_j\).
Such lifts exist over \(\Z\) by the incidence description of
\(H_0(C_M)\). The top representative in the pooled end resolution is
\(v m_0 u\), with an end-resolution degree one on each end.
The first resolution boundary lifts in the middle to
\(\sum_i x_i h_i u-\sum_j v k_j y_j\).
The next resolution boundary gives
\[
                   Y=\sum_{i,j}x_i(h_i b_j-a_i k_j)y_j.
\]
The middle derivative is zero. Applying the two connecting maps of
Section~\ref{sec:pool} sends the pooled basis vector to the image of
\(Y\) in \(V\). In particular the connecting lift carries coefficient
one over \(\Z\).

Differentiate \(Y\) in the two end factors. The cross terms cancel
using \(d_Lv=d_Ru=0\), and the degree \(212\) tensor signs give
\[
 \gamma(v,u)=\bigl(p_L(v)u,\;v p_R(u)\bigr),\qquad
 p_L(v)=\sum_i (d_Lx_i)h_i,\quad p_R(u)=\sum_j k_j(d_Ry_j).
\]
The adjacent identities
\[
 D_3\Bigl(\sum_i x_i h_i\Bigr)=v m_0+p_L(v),\qquad
 D_3\Bigl(\sum_j k_j y_j\Bigr)=m_0u-p_R(u)
\]
give the signs \([p_L(v)]=-[v m_0]\) and
\([p_R(u)]=[m_0u]\).
The exact checks \suppref{E2} use these signs in both orientations.
With seams reflected and word order reversed, the middle generators
satisfy \(T,B\mapsto -T,-B\) and \(E\mapsto E-T+B\).
Swapping factors of degrees \(a,b\) contributes \((-1)^{ab}\).

For a parked product \(z_S t_a z_T\) put the extra letter on one rail
of one end before taking the lift. Its two halves can be computed
with the extra letter on the exterior seam of the adjacent complex.
Indeed \(T_a,B_a,E_a\) connect the shared and exterior placements of
this letter in middle degree zero. Multiply the connecting
one-chain by the closed six-label end cycle. Its boundary is the
difference of those placements since the end boundary is zero.
This also identifies the two exterior rails in homology on these
cycles. Accordingly the left adjacent component of the parked
correction is the negative of the exterior pad of \(z_S m_0\).
The right component has the reflected sign and formula. In either
orientation the exterior factor in \(\mathcal R\) is a six-support
detector, with any appended letter absorbed by balancing.

\subsection{The parity of every new relation}
\label{sec:parity}
The normalization in Section~\ref{sec:end} defines a binary map
\[
       \beta:W_S/2 W_S\longrightarrow A_7/2 A_7,\qquad
                         v\longmapsto [v m_0]\bmod 2 .
\]
To check independence of lift, two normalized lifts differ by
a member of \(P_{\mathrm{pad}}\cap\ker p\).
Its ordinary contributions have total coefficient zero for each
generator and each set of complementary letters, by the ordinary
pooled left inverse. Their placements give the same adjacent class:
move their padding through the connected middle incidence graph
and multiply the fillings by the closed end generator. The detector
pads are even by the six-label identity below and exterior padding.
This proves the asserted well-definedness. The degree-two chain quotient
contains \(A_7\) with free quotient, so mod-two boundary membership
there tests the displayed map.

Here is the finite calculation of \(\beta\) \suppref{E2,E3}. A single
\(128\)-term pooled-zero witness \(w\) has a binary preimage of its
adjacent column. Modulo the old pads, its relabellings span
\(209\) independent directions. A relative five-internal support
readout computes this span, reducing by the lower boundary and by
the six-label detector pads. Fourteen complementary normalized vectors
are verified by their independent relative six-internal readouts.
The latter vanish on \(F_5Z\) and the padded generators. Together
the \(209+14\) vectors form a basis of \(W_S/2 W_S\).
The boundary certificate removes \(201\) signed unit orbits of the
\(238\) source shapes in the seven-label adjacent matrix.
It expands the \(336\)-column preimage of the witness and the fourteen
explicit preimages of the complementary vectors in the residual with
\(37\cdot 7!\) columns. Expansion is entrywise in \(\F_2\) and compares
with the reduced target from the same signed model. The lower pad lattice is generated by seam multiples of the cycle groups on supports of size at most six. It is stable under relabelling. Equivariance
implies vanishing on the \(209\)-dimensional orbit span. Thus
\(\beta=0\). The \(223\) generators used to prove the integral
splitting may be any integral basis of \(W_S\). The binary basis
certifies parity on all of it.

\subsection{Integral halves and deletion}
\label{sec:deletion}
On a six-set there is a cycle \(h\) and an integer functional \(f\)
on \(A_6\) with
\[
                           [z m_0]=2[h],\qquad f([h])=1 .
\]
The certificate \suppref{E4} obtains \(h\) by applying \(94\) unit
orbit removals, then subtracting a specified \(1{,}080\)-column
integral combination from the reduced \(z m_0\). The difference
is twice the \(10{,}500\)-term cycle. It verifies that the original
\(159\)-entry functional kills all \(103\cdot6!\) degree-three
columns and takes values \(2,1\) on the double and its half.
The half is primitive. The signed version on the right adjacent
complex follows by reflection, with the detector sign chosen to
read \(1\) on the signed half.

For a seven-set \(S\) and \(a\in S\), relabel \(h,z,f\) increasingly
on \(S\setminus\{a\}\). Append \(a\) at the far end of the top
exterior word by \(j_a\), and put \(h_a=j_a h\),
\(z_a=j_a(z m_0)\). Padding commutes with every near-end boundary
insertion and with the transfers on fixed internal words.
Thus \([z_a]=2[h_a]\). The bottom placement gives the same
class on the double by the incidence argument for parked products.

Define \(D_b^{\mathrm{del}}\) on the reference-reduced marked
complex by erasing a stationary \(b\) and killing a summand with
active mover \(b\). Erasure commutes with the insertions at other
vertices. The two faces of the active \(b\) erase to the same word
with opposite signs. Balancing also commutes with erasure.
This proves the chain map identity on the marked complex. Transport
it to the transferred complex by inclusion, deletion, then
projection. In homology the equations
\(D_a^{\mathrm{del}}j_a=1\) and
\(D_b^{\mathrm{del}}j_a=j_a D_b^{\mathrm{del}}\) for \(b\ne a\)
follow from the marked complex and the chain homotopy equivalences.

For each of the six labels of the literal \(z\), the certificate
checks \(D_b^{\mathrm{del}}[z m_0]=0\) on five labels.
It includes \(z\) as \(17{,}122\) marked terms, deletes, and
projects to the retained square. In degree two the projection is the
unperturbed coefficient of \(C_{11}\) on two internal words of length
at least two, with zero projection otherwise
(Appendix~\ref{app:transfer}). The projected deletions have
\(72,64,64,24,0,0\) terms, respectively. For each surviving square
the top and bottom placements of the complementary letter have
opposite coefficients. A middle \(E\)-move on that letter fills the
pair with the sign in Appendix~\ref{app:transfer}. The certificate also
checks cancellation of all end emissions of these fillings, which is
needed for the boundary identity in the adjacent complex.

Define \(\ell_b=f_{S\setminus\{b\}}\circ D_b^{\mathrm{del}}\) on \(A_7\).
When \(b=a\), deletion undoes padding and reads \(1\) on \([h_a]\).
When \(b\ne a\), the deleted-double fill gives
\(2\ell_b([h_a])=\ell_b([z_a])=0\) in \(\Z\).
Consequently
\begin{equation}\label{eq:deletion}
                           \ell_b([h_a])=\delta_{ba}.
\end{equation}
This identity proves a primitive rank-seven subgroup and supplies
the integral splitting used in the full boundary.

\subsection{The comparison before localizing at two}
\label{sec:comparison}
The free exterior \(Z_R,Z_L\) bases in \eqref{eq:lower} split the
carrier into adjacent mixed groups on complementary labels, indexed
by orientation and the chosen homogeneous exterior generator.
Indeed, balancing a free exterior module moves all its seam words
to the adjacent side. The support of the generator includes any label
parked in one of its defining terms. In particular \(z\) has support
six although its individual terms use four or five internal labels.

By \(\beta=0\) and the six-label doubling, both components of every
new relation are even in their mixed groups. Choose their halves
on a basis and extend linearly, giving \(e:E_{\mathrm{new}}\to\mathcal R\)
where \(E_{\mathrm{new}}\) is the free group of the \(765{,}336\)
new directions. Project to the exterior-seven slots of the chosen
normalized generators. On each such slot apply the signed six-label
functional on the complementary adjacent group. This defines
\(r\) with \(re=1\), because in that slot the half is the given
exterior coefficient times the primitive signed six-label half.
The parked halves have exterior support six, so lie in \(\ker r\).

For the parked halves inside \(\ker r\), fix an exterior right
detector \(z_T\). Its left adjacent summand has seven complementary
labels. The old coefficients are the choices of \(a\) in that
complement. The negative deletion readouts \(-\ell_b\) of
\eqref{eq:deletion} recover those coefficients with their left sign.
Each detector support \(T\) has its own summand, so these readouts
split the entire parked half subgroup, of rank \(12{,}012\).
The right component of each such relation is even by the reflected
padding identity. The old/new splittings show that
\(\im\gamma\) is exactly twice the image of their combined integral
split inclusion. The count of independent halves is
\(765{,}336+12{,}012=777{,}348\).

\begin{proposition}\label{prop:l122}
With \(A_9\) the adjacent homology just defined,
\[
 \tors H_4(F_{13}(G);\Z)
       \cong
       (\Z/2)^{777348}\ \oplus\
                     (\tors A_9)^{\oplus8580}.
\]
\end{proposition}

\begin{proof}
Both sets of half relations are supported on exterior sizes six and
seven. The exterior groups of support at least five use at most
eight adjacent labels. Their adjacent homology is torsion-free by
the adjacent result in \cite[\S6]{sequel}, with exact replay in
\suppref{E0}. The split halves therefore account for all torsion
in these slots. Exterior size four contributes
\(2\binom{13}{4}\cdot6=8{,}580\) unaffected copies of the nine-label
mixed group, whose torsion equals \(\tors A_9\) by the primitive
mixed comparison.

The preceding full-boundary filtration has free upper quotients
because \(\im\Delta\) is primitive. Thus the torsion of its lower
quotient is the torsion of \(C_4/\im D_5\). The exact sequence
\[
 0\longrightarrow H_4(C)\longrightarrow C_4/\im D_5
                   \longrightarrow\im D_4\longrightarrow0
\]
has free last term, as \(\im D_4\subset C_3\).
Finally the integral chain equivalence with the ordinary cubical
spine in Appendix~\ref{app:geometry} identifies \(H_4(C)\) with
singular homology of \(F_{13}(G)\).
\end{proof}

\section{The nine-label adjacent boundary at two}
\label{sec:rank}
Write \(B=D_3:C_3(LM;9)\to C_2(LM;9)\) in the transferred
model with four parked words, two shared and two exterior.
The degree-two chain quotient has the same torsion as \(A_9\) because
its quotient by \(A_9\) is the free group \(\im D_2\).
We will prove that \(B\) has primitive image over \(\Z_{(2)}\).

\subsection{The signed matrix and orbit removals}
\label{sec:nine}
In degree three the types are an end square with a middle move,
or an end move with a middle square. A \emph{shape} fixes the
coordinate types and word lengths. Permuting the labels fills its
ordered slots. Each of its labelled copies occurs once in a
regular \(S_9\)-orbit. In the first type the end square uses \(r\)
letters and has \(r-3\) internal splits. After choosing \(T,B,E\)
for the middle move there are \(8-r\) letters for the four parked
words. This gives \(3\sum_{r=4}^{8}(r-3)\binom{11-r}{3}=378\)
shapes. In the second type an end singleton leaves six letters
for the middle rung word and four parked words. Use the bottom
singleton and the closed difference of the two singletons as a
unit change of basis. Each has \(\binom{10}{4}=210\) shapes.
The paired end move uses two letters and contributes
\(\binom{9}{4}=126\) shapes. Thus \(B\) has \(924\) source shapes.
The signs come from the adjacent tensor differential and
Appendix~\ref{app:matrix}. The independent enumeration checks the
complete signed shape multiset \suppref{R1}.

Use one copy of \(\Z[S_9]\) per regular orbit. A matrix entry at
one orbit row is a finite sum of signed right multiplications.
When it consists of just one signed permutation, its inverse
is integral and the full orbit splits off by row and column
operations. At each of the \(672\) pivots the replay checks that the target
orbit contains a single term with coefficient \(+1\) or \(-1\).
In each source and residual column, the checker requires every labelled
row to occur at most once. Comparing the resulting coefficients therefore
verifies the same sums used to construct the representation matrices
\suppref{R1}.
The residual \(B_0\) has \(252\) source shapes, of which \(200\) are nonzero, and \(396\)
touched target orbits. Removed zero source columns and unused
target rows contribute no torsion. Every removed pivot has unit
Smith factors, so the \(2\)-primary question reduces to \(B_0\).

\subsection{Detection by three odd-order subgroups}
Let \(\Pi=C_3\wr C_3\) act on three triples of letters.
A group element has block rotation \(r_\Pi\) and inner shifts with
sum \(s_\Pi\), both in \(\Z/3\). The homomorphisms \(r_\Pi,s_\Pi,s_\Pi-r_\Pi\)
have kernels \(H_1,H_2,H_3\) of order \(27\). We use left actions
of these subgroups on the regular orbits. We claim that
equality of the rational and binary ranks of all three fixed maps
\(B_0^{H_i}\) implies primitivity at two.

In fact put \(\mathcal D=(\operatorname{coker}(B_0\otimes\Z_{(2)}))[2]\),
where brackets denote elements killed by two. This is a
finite-dimensional \(\F_2[S_9]\)-module. Averaging over a subgroup
of odd order is a projection over \(\Z_{(2)}\) and over \(\F_2\).
Taking fixed vectors is exact in either case. It commutes with
forming the cokernel and with taking elements killed by two.
The fixed chain groups are free over \(\Z_{(2)}\) and their
reductions are the binary fixed groups by the same averaging.
The rank comparison therefore forces \(\mathcal D^{H_i}=0\) by Smith form.

The eight simple \(\F_2[S_9]\)-modules are \(D^\lambda\) for the
partitions of nine with distinct parts. Use the Specht module
modulo the radical of its invariant form \cite[Chapter~11]{james}.
The table records the dimensions of their fixed spaces
\suppref{R5}.
\[
\begin{array}{c|rrr}
\toprule
\lambda & H_1&H_2&H_3\\
\midrule
(9)&1&1&1\\
(8,1)&2&0&0\\
(7,2)&2&0&0\\
(6,3)&4&4&2\\
(6,2,1)&2&0&2\\
(5,4)&0&0&2\\
(5,3,1)&0&4&0\\
(4,3,2)&0&4&6\\
\bottomrule
\end{array}
\]
For this calculation average each standard-tableau polytabloid
over the subgroup. In the tabloid basis with its standard dot
product, the rank of the Gram matrix of the averages is the
displayed fixed-space dimension. Indeed averaging is self-adjoint,
and a fixed vector pairs with any vector through its average.
The radical on the fixed vectors is therefore the fixed part of
the original radical. Exactness of taking fixed spaces identifies
the Gram quotient with the simple fixed space. The checker generates
the groups and averages directly, one partition at a time.
Every simple in the table is detected by one of the three subgroups.
If \(\mathcal D\ne 0\), one of its simple composition factors has a
nonzero fixed space and exactness forces the corresponding
\(\mathcal D^{H_i}\ne0\). Every nonzero finite \(2\)-primary group
contains an element of order two. Hence \(\mathcal D=0\) proves
primitivity at two.

\subsection{The fixed-space ranks}
Use \(\omega^2+\omega+1=0\) over \(\Z_{(2)}[\omega]\), with
residue field \(\F_4\) and fraction field \(\Q(\omega)\).
For a quotient map \(f\) among \(r_\Pi,s_\Pi,s_\Pi-r_\Pi\), let
\(\chi(h)=\omega^{f(h)}\).
For each orbit \(\Pi g\) of left multiplication on \(S_9\), choose \(g\) and take
\[
                  v_g=\sum_{h\in \Pi}\chi(h)^{-1}e_{hg}.
\]
These vectors form a basis of the \(\chi\)-space, one per coset.
Right multiplication by \(a\) sends \(v_g\) to \(\chi(k)v_{g'}\)
when \(ga=kg'\) with \(k\in \Pi\) and \(g'\) the chosen representative.
Thus each unit permutation term of \(B_0\) acts by a permutation
with cubic phases on \(9!/81=4{,}480\) coordinates per orbit.
This gives \(896{,}000\) source and \(1{,}774{,}080\) target
coordinates for each character. The exporter and a separate
coset normalizer verify the resulting matrices from the signed
orbit terms \suppref{R3--R5}.

For the rational bounds let \(B_\lambda\) be the ordinary Specht
matrix of the group-ring residual. Characteristic-zero
semisimplicity gives the rank on any fixed subspace by weighting
\(\rank B_\lambda\) by the fixed dimension of \(S^\lambda\).
These fixed dimensions are character averages. For a nontrivial
cubic character the weight is
\[
 \frac{\dim (S^\lambda)^{H_i}-\dim(S^\lambda)^\Pi}{2}.
\]
The equality of the two nontrivial multiplicities follows by
conjugation. The ordinary ranks come from exact localized
eliminations with execution records and exact rational
eliminations with pivot journals. At a rational pivot \(p\) in
row \(r\) of column \(c\), replace another column \(v\) by
\(p v-v_r c\), divide by its nonzero content if needed, and
remove the pivot row and column. The updates are exact over
\(\Q\), and a terminal zero residual supplies the upper bound.
The evidence index gives the replay for each block. Independent
character summation checks the weights \suppref{R1--R3}.
The twenty-eight earlier blocks contribute
\(266{,}912,247{,}978,225{,}761\) to the three cubic ranks.
The remaining blocks of shapes \((4,3,2)\) and \((3,3,2,1)\)
have ranks \(10{,}699,11{,}518\), each with weights \(1,2,3\).
They have zero \(\Pi\)-fixed dimension. This gives the three
rational cubic bounds in the table below.
The \(\Pi\)-fixed rational rank \(289{,}128\) comes from its
twenty-four contributing ordinary blocks, and its independent
binary traversal of the full fixed input attains that value
\suppref{R1,R2}.
Vanishing minors over \(\Q(\omega)\) vanish in the coefficient
ring and after reduction to \(\F_4\). Thus each rational cubic
rank is an upper bound in characteristic two.

For each cubic matrix \(M=B_0^\chi\) over \(\F_4\), work in the
codomain \(\F_4^{896\,000}\) of \(M^{\mathsf T}\). Quotient by selected
columns of \(M^{\mathsf T}\), indexed by original rows of \(M\).
Select a column with one or two live entries in the current quotient.
A one-entry relation kills one coordinate. A two-entry
relation identifies the two coordinates by their prescribed
unit ratio. Each accepted relation is nonzero in the current
quotient, raises the removed rank by one, and remains zero in all
further quotients. If \(J\) is the span of the accepted
columns before quotienting, then
\(\rank B_0^{\chi}=\dim J+\dim\bigl(\im((B_0^\chi)^{\mathsf T})/J\bigr)\).
The reduced matrix represents the image in this quotient.
The journal of original column indices and the entrywise
check of the reduced matrix certify \(22{,}400\) removals
for each character \suppref{R3--R5}. Sparse elimination over
\(\F_4\) supplies the residual lower bounds below. A separate
binary calculation represents multiplication by \(\omega\) on
the basis \(1,\omega\), so the rank after restriction of scalars
is twice the \(\F_4\) rank. It attains twice each stated residual
bound. The committed prefixes thus meet the rational upper bounds.
\[
\begin{array}{c|r|r|r|r}
\toprule
 f & \text{Cubic rank over }\Q(\omega)
 & \text{Residual over }\F_4
 & \text{Binary residual}
 & \rank B_0^{\ker f}\\
\midrule
r_\Pi&289{,}129&266{,}729&533{,}458&867{,}386\\
s_\Pi&292{,}412&270{,}012&540{,}024&873{,}952\\
s_\Pi-r_\Pi&292{,}412&270{,}012&540{,}024&873{,}952\\
\bottomrule
\end{array}
\]
The last column adds \(289{,}128\) to twice the cubic rank. This
is the fixed rank over both \(\Q\) and \(\F_2\): extension to
the roots of unity preserves rank, and the \(H_i\)-fixed part
splits into the trivial \(\Pi\)-part and two conjugate characters.
All denominators in these group projections are odd.

The detection argument now proves \(\tors_2 A_9=0\).
For an aggregate check, weighting the thirty ordinary ranks by
their dimensions gives rank \(23{,}597{,}126\) for \(B_0\) over
\(\Q\), hence also over \(\F_2\) by primitivity at two. Restoring
the \(672\cdot9!\) removed unit columns gives rank \(267{,}452{,}486\)
for \(B\) over both fields. Combining \(\tors_2 A_9=0\) with
Proposition~\ref{prop:l122} proves Theorem~\ref{thm:main}.

\section{Scope, further extensions, and assurance}
Proposition~\ref{prop:l122} identifies the possible odd-primary contribution
with the odd-primary torsion of an explicitly specified adjacent
homology group. Theorem~\ref{thm:main} settles the \(2\)-primary subgroup.
The signed comparison is in integral chains. The computation of the
nine-label matrix uses no odd-prime rank assertion.

\paragraph{Research standard and verification.}
Theorem~\ref{thm:main} and Proposition~\ref{prop:l122} are
provisional under the author's own
\emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R v2.6, editorial edition 2) \cite{aimr,readability}.
The proof combines written chain comparisons with exact arithmetic
in Python, Node.js and .NET. Lean verifies the ordinary cubical
comparison with singular homology in all label counts and degrees
for this graph, and its signed degree-four and degree-five
comparison in all label counts. The saved theorem on the
\(924\) order-two classes is at twelve labels \cite{first,sequel}.
The thirteen-label transfer to balanced words and the subsequent
rank argument use the written proof and computational support.

\paragraph{AI assistance and review.}
Robert Barritz directed the research, and OpenAI Codex assisted with
proofs, computations and drafting. Claude (Anthropic) and ChatGPT
(OpenAI) reviewed earlier drafts and checked selected computations.

\paragraph{Support and corrections.}\hypertarget{support}{}
The companion \nolinkurl{Thirteen_Label_2_Primary_Support_V1.zip}
includes the manuscript source and the exact replay archives.
Its \texttt{README.md} maps the support references in this paper to
the inputs and checks. The block evidence index is at
\nolinkurl{report/ORDINARY_BLOCK_EVIDENCE.md}. The verification report
is at\par\noindent\nolinkurl{report/VERIFICATION_AND_REPRODUCIBILITY.md}.
The repository record gives the reuse terms for original material.
Inherited terms are documented in \nolinkurl{report/RIGHTS_AND_EDITION.md}.
For a correction, give the edition and affected statement at
\href{https://tally.so/r/XxVr7O}{https://tally.so/r/XxVr7O}.
The author is responsible for corrections.

\appendix
\section{The cubical and singular comparisons}\label{app:geometry}
The cube rule of Section~\ref{sec:model} uses the following realization
of the ordered cubical model \cite[Theorem~2.3]{luetgehetmann}.
Later accounts include \cite[Theorem~1.17]{luetgehetmann-phd} and
\cite{cl}.
For the related unordered models, see \'Swi\k{a}tkowski and
An--Drummond-Cole--Knudsen \cite{swiatkowski,subdivisional}.
The construction here applies to any finite label set on the
reduced graph. Give every
edge length one. For the \(m>0\) labels on an edge use left and
right parameters \(l,r\in[0,1]\) and positions
\begin{equation}\label{eq:pos}
              \frac{l+j}{l+m-1+r}\quad (0\le j<m).
\end{equation}
An active vertex uses its parameter for the chosen half-edge
and parameter one elsewhere. An edge word here includes its
mover or movers, followed in order from left to right. A zero
parameter puts the mover at the vertex. A one parameter inserts
it in the stationary word. When one endpoint label is assigned
to the vertex, the shortened word with parameter one on
that side has the same remaining positions. For example
\(l=0\) reduces the numerator \(j\) to \(1+(j-1)\) and gives
the same denominator for a word of length \(m-1\).
The formula also agrees at simultaneous shortening on the two
ends. The distinct-label rule excludes two movers sharing a
single label. If an edge loses its last label, its word is empty.

For the retraction, in a configuration with an unoccupied vertex,
take the ratio of the first gap to the next gap on each incident
edge, cap it at one, and use one for an empty edge. For a singleton
the next gap is the distance to the other endpoint. Divide each
capped ratio by the minimum of the other capped ratios and cap
again at one. At most one resulting parameter is less than one.
At an occupied vertex use one on every incident edge, leaving
the occupant fixed. For a singleton edge the uncapped ratios at its
ends are reciprocal, so that label cannot be selected at both ends.
The parameters place the configuration in the cubical image by
\eqref{eq:pos}. On that image the ratio construction recovers the
edge parameters: an interior consecutive gap is the common
denominator's reciprocal, and for a singleton with one parameter
less than one the opposite parameter is one. All nonselected
ratios at an unoccupied vertex cap to one.

Interpolate every interior label affinely from its original
position to its normalized one, fixing vertex labels.
The interior positions and every consecutive gap stay positive
on the appropriate side throughout. For continuity, use the finitely
many closed layouts in the configuration space that specify allowable
closed edges or vertices and weak order of each word.
Within a layout the ratio formula is continuous in the interior.
As an endpoint label reaches an unoccupied vertex, its capped ratio
tends to zero and the other ratios there stay positive, since the
limit is collision-free. Its parameter tends to zero and the
other parameters there tend to one. At the opposite end, removing
the endpoint label gives the same next-gap limit, including the
case of a remaining singleton. The shortening identity of
\eqref{eq:pos} gives agreement on every shared layout boundary.
Distinct disappearing endpoint labels can be treated together using
the two-end shortening identity. The interpolation is therefore a
continuous homotopy and is constant on the cubical image. This is
a deformation retraction.

The finitely many cubes have disjoint interiors and the stated
face identifications, yielding a CW structure. Orient coordinates
by \(L_T,L_B,M_T,M_B,R_T,R_B\). The standard relative cube class
has facet coefficients \(+(-1)^e\) at parameter one and
\(-(-1)^e\) at zero, for coordinate rank \(e\) from zero.
Naturality of the relative boundary for the skeleta and excision at
the facet identify these coefficients with the cellular incidences.
A coordinate omitted from the facet leaves the same order on all
surviving coordinates. If a target cell is reached more than once,
sum the incidences. Nonincident cells contribute zero. The resulting
signed cellular boundary has exactly the word formulas on the
same bases in consecutive degrees. Equivalently, using the relative
orientation convention of \cite[\S2]{first}, whole-degree signs
can be absorbed into degrees three and five without changing the
common degree-four coordinates. Cellular homology of the spine
computes singular homology \cite[Theorem~2.35]{hatcher}.
The archived Lean declaration
\texttt{skeletal\_homology\_to\_ordered\_config} identifies skeletal
homology with integer singular homology of the ordered configuration
space for this graph in every label count and degree. The signed
comparison in degrees four and five also holds in every label count.
Both specialize to thirteen. The Lean development uses the
\href{https://github.com/Deicyde/hatcher-at/tree/b0f25ecf42107591877064155771c932f91f964d}{pinned \texttt{hatcher-at} dependency}.
The archive documents these declarations and the separate
twelve-label theorem \suppref{G}. The transfer to the balanced word
complex used below is given by the written argument.

\section{From cubical chains to the matrices}\label{app:matrix}

\subsection{Word coordinates and reference moves}\label{app:words}
We give the local coordinate construction of \cite[Appendix~A]{sequel} explicitly. Use the cubical coordinates of Section~\ref{sec:model}. A mover is
specified by its vertex, half-edge and label. Stationary labels are
ordered on each edge, and there may be one occupant at any inactive
vertex. All labels in a state are different. The two moves at opposite
ends of a single edge are allowed when their labels differ.
Use the vertex order \(L_T,L_B,M_T,M_B,R_T,R_B\). Removing an active
coordinate has sign \((-1)^a\), where \(a\) is the number of active
vertices before it. The two faces, in that order of coefficients, are
insertion at the chosen end of the word and occupancy of the vertex.

Orient the internal words from top to bottom. On an interface read
each completed rail word from left to right. With that orientation, the
two actions on a cut word concatenate its two parts, and a balancing
relation moves a cut past one letter. If a half-word is stored outward
from the vertex on the right, reverse it when forming the completed
word. Distinct splits of that completed word form a path, so their
quotient is free on the completed word. This gives the chain
identification between the balanced local product and ordinary signed
word chains. Insertions at opposite ends of an edge commute on
disjoint labels. In the cut pieces all seam actions are at the ends
away from the retained vertices.

At each retained vertex choose its incident seam as reference at an
end column, and its left seam in the middle column. Replace an
occupant \(a\) by occupancy of \(a\) minus insertion of \(a\) into the
reference edge with the vertex empty. Pair this new generator with the
reference move. Its boundary there is a signed unit. Replace each
other move by its difference from the reference move on the same
label. The remaining local basis has the empty vertex and those
differences. For each reference pair the elementary homotopy sends
the new occupant to the negative reference move, with the sign of its
position among the active coordinates. The other faces commute with
the insertion operation and anticommute with this homotopy with the
tensor signs. Thus the reference cancellation is a chain contraction.
It preserves labels and commutes with all seam padding. In particular
each remaining move has boundary chosen insertion minus reference
insertion. These are the chains on which the following transfer acts.

\subsection{Local contractions and differentials}\label{app:transfer}
The internal count includes movers and stationary labels on internal
edges. Write the differential after reference reduction as
\(d_0+\delta\). Here \(d_0\) inserts into internal edges and \(\delta\)
inserts onto seams, with the signs above. The former preserves
internal count. Each term of the latter reduces it by one. In the
following incidence complexes the empty mark state is in degree zero,
marks are in degree one, and a pair of marks is in degree two.

\paragraph{An end column.}
The two internal arcs are indexed \(0,1\). Fix their completed
words \(x,y\), putting each mover at the corresponding word end.
A nonempty arc \(j\) has top mark \(U_j\) and bottom mark \(V_j\).
A double mark \(C_{uv}\) is allowed precisely when the first
letter of arc \(u\) differs from the last letter of arc \(v\).
The internal boundary sends a mark to the empty mark state and
sends \(C_{uv}\) to \(V_v-U_u\). The seam boundary of \(C_{uv}\)
moves the top letter to the near end of the top seam with sign
minus, leaving the bottom mark. Moving the bottom letter has
sign plus and leaves the top mark. For a single mark the seam
boundary has sign minus. In both cases remove the emitted letter
from the completed internal word. End seam words in these local
formulas are read outward.

Choose a breadth-first forest with vertices visited in the order
\(U_0,U_1,V_0,V_1\), and with neighbours in the displayed arc order.
For a nonempty graph let \(U\) be its first root. Send the empty
mark state to \(U\) by \(h\), and send a mark to its oriented forest
path from its own root. In degree one project a mark to its root
minus \(U\), and on degree two project an edge to the edge minus the
forest path between its ends. Take coefficients in the reduced
generators listed below. The inclusion \(i\) inserts these generators
as their displayed cycles, and \(h\) is zero on double marks.
For an empty graph keep the degree-zero state. The path identities
give \(d_0h+hd_0=1-ip\), where \(p\) denotes the projection. They also
give \(pi=1,\ h^2=0,\ hi=0,\ ph=0\).

The retained generators with empty seams are:
\[
\begin{array}{c|l}
\text{degree}&\text{generator and internal words}\\ \hline
0&\text{empty state, } x=y=\varnothing\\
1&\eta_j(a)=U_j-V_j,\ \text{one letter }a\text{ on arc }j\\
1&\rho_{a,b}=U_0-U_1,\ (x,y)=(a,b)\\
2&z(x,y)=C_{00}-C_{01}-C_{10}+C_{11},\ |x|,|y|\geq 2 .
\end{array}
\]
If one arc is empty there is at most one edge, with two components
only for a singleton. When both arcs are nonempty, remove from
\(K_{2,2}\) exactly the diagonal edge for each singleton arc. The
only disconnected such graph occurs with two singleton arcs, giving
\(\rho\). A cycle exists exactly when both arcs have length at least
two. This proves the four-label lower bound for \(X_L,X_R\) and hence
for their kernel bases. The four-label square count is \(4!=24\)
on a fixed four-set. The checked rank 18 gives the six generators
for each four-set in Proposition~\ref{prop:l122}.

\paragraph{The middle column.}
At each vertex write \(s\) for right seam minus left seam and \(r\)
for rung minus left seam. Fix the \(s\)-moves and their labels, and
the completed rung word. On the remaining vertices apply the same
augmented-mark contraction to the \(r\)-marks of the rung, taking the
top mark first when present. If a fixed \(s\)-move precedes an
\(r\)-move, use its tensor sign on \(d_0\) and on the inverse unit
or path in \(h\). With both \(s\)-moves the block has just one
degree-two state for every stationary rung word \(w\). With one
\(s\)-move only the empty rung survives. With no \(s\)-move, an empty
rung gives the degree-zero generator, and a singleton rung label
\(c\) gives \(r_T(c)-r_B(c)\). Longer completed rung words give a
single edge joining the two marks, so those blocks are acyclic.
The degree-one generators used in the matrix are \(T_a=s_T(a)\),
\(B_b=s_B(b)\) and \(E_c=r_T(c)-r_B(c)\). The degree-two generator is
\(W(a,b,w)=s_T(a)s_B(b)\) with stationary rung word \(w\).

For a rail \(j\), write its two seam words as \((l_j,r_j)\), both
read left to right. Define the operation \(\mathcal D_j(a,u)\) on a
basis state to replace those words by the difference
\[
       (l_j u, a r_j) - (l_j a u,r_j).
\]
The letters \(a,u\) in this expression are removed from their mover
or rung positions. Let \(\mathcal I_j(c)\) insert \(c\) at the right
end of \(l_j\). Degree-one boundaries are
\[
 d_1T_a=\mathcal D_T(a,\varnothing),\qquad
 d_1B_b=\mathcal D_B(b,\varnothing),\qquad
 d_1E_c=\mathcal I_B(c)-\mathcal I_T(c),
\]
each applied to the empty middle state with the given seam words.
For a rung word \(w\), empty words allowed, the degree-two boundary is
\begin{align}\label{eq:middle-explicit}
 d_2 W(a,b,w)={}&\mathcal D_T(a,w)B_b
             -\mathcal D_B(b,\operatorname{rev}w)T_a\\
 &+\sum_{w=u c v}
   \mathcal D_T(a,u)\mathcal D_B(b,\operatorname{rev}v)E_c .\notag
\end{align}
The sum has one term for each letter \(c\), with its prefix \(u\)
and suffix \(v\).

\paragraph{Transfer rule and signs.}
For each local block let \(i,p,h\) be the inclusion, projection and
homotopy just specified. On a reduced generator set
\[
 I=(1+h\delta)^{-1}i,\qquad d_{\mathrm{red}}=p\delta I.
\]
The other two perturbed maps are \(P=p(1+\delta h)^{-1}\) and
\(H=(1+h\delta)^{-1}h\). These are finite sums in each label grade:
every \(\delta\) drops internal count and \(h\) preserves it.
The perturbation lemma \cite[Basic Perturbation Lemma]{crainic}
gives \(PI=1\), \(dH+Hd=1-IP\) and the signed chain maps
\(I,P\). The sign here corresponds to \(d_0h+hd_0=1-ip\).
This is also an algorithm for all end boundaries. For example
\(d_1\eta_j(a)\) is bottom insertion minus top insertion. The
boundary of \(\rho_{a,b}\) is top-seam prefix \(ab\) minus prefix
\(ba\), obtained by one further \(-h\delta\) step.

For the middle formula, the successive terms are obtained by emitting
one mover to a seam and, if a lift is needed, marking the nearest
available letter of the rung. If \(s_B(b)\) survives, every rung
letter is emitted at the top in order, giving \(\mathcal D_T(a,w)\).
If \(s_T(a)\) survives, the bottom emissions are in reverse order
and the coordinate sign is minus. To leave \(E_c\), the bottom
emits the suffix until its \(r\)-mark selects \(c\), and the top
then emits the prefix. The path homotopy at a top root is zero, so
the other order of starting these two emissions contributes no
\(E_c\). The remaining bottom mark projects with coefficient
\(-1\) on \(r_T(c)-r_B(c)\), which cancels the sign of the first
bottom emission. This gives the last line of \eqref{eq:middle-explicit}.
All seams already present are carried along by the same near-end
insertions.

The maps commute with padding at far ends, because the incidence
forests depend only on internal words and near-end insertions commute
with far-end padding on disjoint labels. Thus they pass through
balancing. For two local contractions the homotopy is
\(H_1\otimes1+(I_1P_1)\otimes H_2\), with the graded tensor sign.
Its commutator with the differential is
\(1-(I_1P_1)\otimes(I_2P_2)\). Iterating supplies the homotopy for
three columns. This proves the requisite integral comparison to
the ordinary word chains of Section~\ref{sec:model}.
Reflection exchanges the two end algorithms, which use the same
arc indexing by reflection. At the middle raw basis it sends
\(s\) to \(-s\) and \(r\) to \(r-s\), with reflected seam words.
On the transferred middle the reflected map is obtained by applying
\(I\), raw reflection and \(P\) in order. Interchanging adjacent
column factors of degrees \(a,b\) adds the sign \((-1)^{ab}\).
These maps identify the adjacent homologies of the two orientations.

\subsection{Indexing the adjacent matrices}
For a basis shape, use the fixed list of types and lengths and
fill its ordered slots with \(1,\ldots,j\) in order. Each other
labelling is a unique permutation relative to this representative.
The end formula and \eqref{eq:middle-explicit} give every
labelled differential by the same near-end operations. In physical
order the adjacent \(12\) boundary is \(d_1\otimes 1-1\otimes d_2\),
and the \(21\) boundary is \(d_2\otimes1+1\otimes d_1\).
Place cuts by concatenation before assigning the target shape and
permutation. If coordinates of one end were stored outward, use
the reversal rule above. These instructions give the matrix that
is evaluated by the exact checks in \suppref{E2--E4,R1}.
The degree-three source basis change for singleton moves in
Section~\ref{sec:nine} affects only integral presentation.
At six, seven and nine labels, respectively, the resulting
source-shape counts are \(103,238,924\), with \(j!\) labelled
columns for each shape.

\end{document}